\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Schauder estimates for parabolic and elliptic systems with constants that do not depend on added generators of Lévy processes},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\EE}{\mathbb E}
\newcommand{\KK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\re}{Re}

\title{Schauder estimates for parabolic and elliptic systems\\ with constants that do not depend on added generators\\ of L\'evy processes}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(A(x,D)\) be a system of \(N\) equations of even order \(p\) in \(\RR^n\) with coefficients in \(C^\gamma\), \(0<\gamma<1\), that satisfies the ellipticity condition of Legendre and Hadamard with the sign of \(-(-\Delta)^{p/2}\). We prove the estimate \(\|u\|_{p+\gamma}\le C(\|A(x,D)u+Mu\|_\gamma+\sup|u|)\) with a number \(C\) that is the same for all generators \(M\) of L\'evy processes, for example for \(Mu=\sum m_{jk}\partial_j\partial_ku+\sum b_j\partial_ju\) with a constant positive semidefinite matrix \((m_{jk})\) and a constant real vector \(b\), and for \(M=-m(-\Delta)^s\) with \(m\ge0\) and \(0<s<1\). For operators \(M\) of the first kind Boccia announced this theorem in 2013. For one real equation of the second order and operators \(M\) of the first order it is due to Krylov and Priola. We also prove such estimates for parabolic systems and in Sobolev spaces. The proof uses the theorem of Boccia that the constants in the Schauder estimates for parabolic systems do not depend on the regularity of the coefficients in the time variable. We solve a parabolic system whose coefficients are translated along the paths of the process, and take the mean value over the paths. For equations that commute with translations this is a method of Krylov and Priola. For equations \(au''+bu'+cu=f\) on the real line with \(a>0\) and \(c\le0\) we find the best constant \(\Lambda_\gamma\) in the inequality \([au'']_\gamma\le\Lambda_\gamma[f]_\gamma\), and we show that \(1<\Lambda_\gamma<2\). An example of two equations of the second order in the plane shows that the theorem is false for systems for which \(\partial_tu=A(x,D)u\) is parabolic only in the sense of Petrowsky.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(0<\gamma<1\). For a function \(v\) on \(\RR^n\) with values in \(\CC^N\) let \([v]_\gamma\) be the supremum of \(|v(x)-v(x')|/|x-x'|^\gamma\) over all \(x\ne x'\). For integers \(k\ge0\) let \([v]_{k+\gamma}=\sum_{|\alpha|=k}[\partial^\alpha v]_\gamma\) and
\[
\|v\|_{k+\gamma}=\sum_{|\alpha|\le k}\sup|\partial^\alpha v|+[v]_{k+\gamma} .
\]
The space \(C^{k+\gamma}\) consists of all \(v\in C^k(\RR^n)\) for which this is finite. For \(N\times N\) matrices we use the same notation. Let \(p\ge2\) be an even integer, \(D=-i\partial\), and let
\[
A(x,D)=\sum_{|\alpha|\le p}a_\alpha(x)D^\alpha
\]
be an operator with \(N\times N\) matrices \(a_\alpha(x)\) of complex numbers. We suppose that there are positive numbers \(K\) and \(\delta\) such that for all \(x,\xi\in\RR^n\) and \(v\in\CC^N\)
\begin{equation}\label{e:conditions}
\|a_\alpha\|_\gamma\le K\quad(|\alpha|\le p),\qquad\re\Bigl\langle\sum_{|\alpha|=p}a_\alpha(x)\xi^\alpha v,v\Bigr\rangle\le-\delta\,|\xi|^p|v|^2 .
\end{equation}
The second inequality is the \emph{condition of Legendre and Hadamard}. An example is \(A=-(-\Delta)^{p/2}\). The classical Schauder estimate is \(\|u\|_{p+\gamma}\le C(\|A(x,D)u\|_\gamma+\sup|u|)\) with a number \(C\) that depends only on \(n\), \(N\), \(p\), \(\gamma\), \(K\) and \(\delta\).

We add an operator \(M\) that commutes with translations and may have large coefficients. Let
\begin{equation}\label{e:generator}
\begin{split}
Mu(x)={}&\sum_{j,k=1}^nm_{jk}\,\partial_j\partial_ku(x)+\sum_{j=1}^nb_j\,\partial_ju(x)-m_0u(x)\\
&+\int\bigl(u(x+y)-u(x)-1_{\{|y|\le1\}}\langle y,\nabla u(x)\rangle\bigr)\,d\nu(y) ,
\end{split}
\end{equation}
where \((m_{jk})\) is a real positive semidefinite matrix, \(b\in\RR^n\), \(m_0\ge0\), and \(\nu\) is a positive measure on \(\RR^n\setminus\{0\}\) with \(\int\min(1,|y|^2)\,d\nu(y)<\infty\). By the theorem of L\'evy and Khintchine these operators are the generators of the L\'evy processes, which are killed with the rate \(m_0\) if \(m_0>0\); see \cite[Theorems~8.1 and~31.5]{Sat99}. Examples are \(m\Delta\), \(b_1\partial_1\), \(-m(-\Delta)^s\) and \(u\mapsto m(u(\cdot+h)-u)\) with \(m\ge0\), \(b_1\in\RR\), \(0<s<1\) and \(h\in\RR^n\).

\begin{theorem}\label{thm:main}
There is a number \(C\) that depends only on \(n\), \(N\), \(p\), \(\gamma\), \(K\) and \(\delta\) with
\begin{equation}\label{e:main}
\|u\|_{p+\gamma}\le C\bigl(\|A(x,D)u+Mu\|_\gamma+\sup|u|\bigr)
\end{equation}
for all operators \(A(x,D)\) with \eqref{e:conditions}, all operators \(M\) as in \eqref{e:generator} and all \(u\in C^{p+\gamma}\).
\end{theorem}

So the coefficients of \(M\) can tend to infinity, and the estimate remains true with the same constant. For one real equation of the second order and operators \(M\) of the first order the theorem is contained in a theorem of Krylov and Priola \cite[Theorem~2.4]{KrPr10}. There the coefficients of the first order can depend on \(x\) and grow at infinity. Boccia \cite[pp.~48--49]{Boc13} announced Theorem~\ref{thm:main} for \(m_0=0\) and \(\nu=0\) as future work, and wrote that it was unknown even for one equation of the second order and that the intended proof works only on the basis of the solvability of parabolic systems whose coefficients are only measurable in time. Our proof has the same basis. (In \cite{Boc13} the parabolic system is \(\partial_tu+(-1)^{p/2}Lu=f\), and the estimate is stated for \(L+M\). If \(p/2\) is even, then the sign of \(M\) has to be changed. For \(L=\partial_x^4\) and \(M=m\,\partial_x^2\) with \(m>0\) the function \(u=e^{i\sqrt mx}\) satisfies \((L+M)u=0\), but \([u]_{4+\gamma}\) tends to \(\infty\) with \(m\).) If the coefficients of \(A\) do not depend on \(x\), then the theorem follows with the method of \cite{KrPr17}, see below. We have not found a proof of the other cases in the literature.

We derive Theorem~\ref{thm:main} from a theorem on parabolic systems. Let \(a_\alpha\), \(|\alpha|\le p\), be measurable functions on \([0,1]\times\RR^n\) with values in the \(N\times N\) matrices such that \eqref{e:conditions} is true for the functions \(a_\alpha(t,\cdot)\) for every \(t\), and let \(A(t,x,D)=\sum_\alpha a_\alpha(t,x)D^\alpha\). For a measurable function \(F\) on \([0,1]\times\RR^n\) with values in \(\CC^N\) let \(\|F\|_\gamma\) be the supremum of \(\|F(t,\cdot)\|_\gamma\) over all \(t\in[0,1]\). Let \(\KK\) be the set of all continuous functions \(w\) on \([0,1]\times\RR^n\) with values in \(\CC^N\) for which \(\|w(t,\cdot)\|_{p+\gamma}\) is a bounded function of \(t\). By the theorem of Arzel\`a and Ascoli the derivatives of such a function with respect to \(x\) of order at most \(p\) are continuous on \([0,1]\times\RR^n\).

\begin{theorem}\label{thm:parabolic}
Let \(\|F\|_\gamma<\infty\), and let \(M\) be as in \eqref{e:generator}. There is exactly one function \(w\in\KK\) with
\begin{equation}\label{e:parabolic}
w(t,x)=\int_0^t\bigl(A(s,x,D)w+Mw+F\bigr)(s,x)\,ds\qquad(0\le t\le1,\ x\in\RR^n) .
\end{equation}
There is a number \(C_1\) that depends only on \(n\), \(N\), \(p\), \(\gamma\), \(K\) and \(\delta\) with \(\|w(t,\cdot)\|_{p+\gamma}\le C_1\|F\|_\gamma\) for \(0\le t\le1\).
\end{theorem}

For \(M=0\) this is a theorem of Boccia \cite{Boc13}. Dong and Zhang \cite{DoZh15} proved similar estimates near the boundary and for systems in divergence form. The proof shows that a number \(C_1\) that is right for \(M=0\) is also right for all other \(M\). In Section~\ref{sec:elliptic} we also show that the equation \(A(x,D)u+Mu-\lambda u=f\) has a solution for all \(\lambda\ge\lambda_0\), where \(\lambda_0\) does not depend on \(M\), and we prove estimates in the Sobolev spaces \(W^{p,q}(\RR^n)\), \(1<q<\infty\) (Proposition~\ref{prop:solvability}, Theorem~\ref{thm:sobolev}).

\emph{The idea of the proof.} Let \(X_t\) be the L\'evy process with the generator \(M\), for \(m_0=0\). If the coefficients of \(A\) do not depend on \(x\), then one solves the equation \(\partial_tv=A(t,D)v+F(t,x-X_t)\) for every path and finds that the mean value \(w(t,x)\) of \(v(t,x+X_t)\) solves the equation \(\partial_tw=A(t,D)w+Mw+F\). Since translations do not change the norms, the estimate for \(w\) has the same constant as the one for \(v\). This is the method of Krylov and Priola \cite{KrPr17}, who use the Poisson process. They consider equations that commute with a group of translations or other affine maps, and also generators of L\'evy processes \cite[Section~7]{KrPr17}. Marino, Menozzi and Priola \cite{MaMePr21} use it for degenerate operators of Kolmogorov. (For estimates in H\"older norms and operators \(M\) of the second order one Gaussian vector is enough in place of a process, see the end of Section~\ref{sec:proof}.) In our case the coefficients depend on \(x\), and the equation does not commute with translations. But this is not necessary. We translate the coefficients too: we solve \(\partial_tv=A(t,x-X_t,D)v+F(t,x-X_t)\). For this we need one constant for all these equations. The paths of \(X\) are not regular in \(t\) and can have jumps. So we need estimates whose constants do not depend on the regularity of the coefficients in \(t\), and these are the estimates of Boccia.

The usual proof with cut-off functions does not work here, because the commutator of \(M\) and a cut-off function has large coefficients. There is also no interior estimate with a constant that does not depend on \(M\). For \(n=2\), \(k\ge1\), \(b=k^2\) and \(r=\frac12\bigl(\sqrt{b^2+4k^2}-b\bigr)\) the function \(u(x)=e^{rx_1+ikx_2}\) satisfies \(\Delta u+b\,\partial_1u=0\). We have \(0<r<1\), and so \(|u|\le e\) in the unit ball. But \(|\partial_2^2u(0)|=k^2\).

Boccia \cite[pp.~48--49]{Boc13} also mentions a more precise statement for one equation in one variable, \([u]_{2+\gamma}\le[au''+bu'+cu]_\gamma\) for constants \(a\ge1\) and \(c\le0\), and says that it seems to be unknown. It becomes true if the right side is multiplied by the number
\begin{equation}\label{e:bestconstant}
\Lambda_\gamma=\max_{r>0}\Phi_\gamma(r),\qquad\Phi_\gamma(r)=e^{-r}+(1-e^{-r})\int_0^\infty re^{-rs}s^\gamma\,ds+\int_0^1re^{-rs}s^\gamma\,ds ,
\end{equation}
and no smaller number is sufficient. For example, \(\Lambda_{1/2}=1.349\ldots\)

\begin{proposition}\label{prop:line}
Let \(a>0\), \(b\in\RR\) and \(c\le0\). For all \(u\in C^{2+\gamma}(\RR)\) we have
\[
a\,[u'']_\gamma\le\Lambda_\gamma\,[au''+bu'+cu]_\gamma .
\]
If \(c=0\) and \(b\ne0\), then this is not true for all \(u\) with a smaller number in place of \(\Lambda_\gamma\). We have \(1<\Lambda_\gamma<2\), and \(\Lambda_\gamma\) converges to \(2\) for \(\gamma\to0\) and for \(\gamma\to1\).
\end{proposition}

For systems the condition of Legendre and Hadamard is stronger than the condition of Petrowsky, which says only that the eigenvalues of the matrices \(\sum_{|\alpha|=p}a_\alpha(x)\xi^\alpha\) have real parts \(\le-\delta|\xi|^p\). For homogeneous operators with constant coefficients this weaker condition is sufficient.

\begin{proposition}\label{prop:constant}
Let \(A(D)\) be homogeneous of degree \(p\) with constant coefficients, and suppose that the real parts of the eigenvalues of \(A(\xi)\) are at most \(-\delta|\xi|^p\) for all \(\xi\in\RR^n\), where \(\delta>0\). There is a number \(C\) that depends only on \(n\), \(N\), \(p\), \(\gamma\), \(\delta\) and an upper bound for the coefficients of \(A(D)\) with
\[
[u]_{p+\gamma}\le C\,[A(D)u+Mu]_\gamma
\]
for all \(u\in C^{p+\gamma}\) and all \(M\) as in \eqref{e:generator}.
\end{proposition}

For variable coefficients it is not sufficient. The system \(\partial_tu=B(x_1)\Delta u\) in the next theorem satisfies it with \(\delta=1\), because \(-|\xi|^2\) is the only eigenvalue of \(-|\xi|^2B(x_1)\).

\begin{theorem}\label{thm:counterexample}
There is a \(2\times2\) matrix \(B\) of smooth functions on \(\RR\) with period \(1\) such that \(1\) is the only eigenvalue of \(B(s)\) for every \(s\in\RR\), and such that the estimate
\[
\|u\|_{2+\gamma}\le C\bigl(\|B(x_1)\Delta u+b\,\partial_1u\|_\gamma+\sup|u|\bigr)\qquad(u\in C^{2+\gamma}(\RR^2)^2)
\]
is not true with a number \(C\) that does not depend on \(b>0\).
\end{theorem}

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{Parabolic systems with translated coefficients}\label{sec:parabolic}

We use the well-known interpolation inequality: if \(0\le j<k\) are integers and \(\eps>0\), then there is a number \(C_\eps\) that depends only on \(n\), \(N\), \(k\), \(\gamma\) and \(\eps\) with
\begin{equation}\label{e:interpolation}
\|v\|_{j+\gamma}\le\eps\,\|v\|_{k+\gamma}+C_\eps\sup|v|\qquad(v\in C^{k+\gamma}) .
\end{equation}

\begin{theorem}[Boccia]\label{thm:boccia}
Theorem~\textup{\ref{thm:parabolic}} is true for \(M=0\), and it remains true with the same number \(C_1\) if we replace the interval \([0,1]\) by \([0,T]\) with \(0<T\le1\).
\end{theorem}

\begin{proof}
In \cite{Boc13} the system is \(\partial_tu+(-1)^{p/2}Lu=f\), and \(L\) is written with the derivatives \(\partial^\alpha\). For \(L=-(-1)^{p/2}A(t,x,D)\) it is our system, and the hypotheses are the same. The existence and the uniqueness are \cite[Theorem~7.3]{Boc13}. For the estimate we set \(w=0\), \(F=0\) and \(A(t,x,D)=A(0,x,D)\) for \(t<0\). By \cite[Theorem~2.4 and Corollary~6.2]{Boc13} for the times \(s\le t\) we have
\[
\sup_{s\le t}\|w(s,\cdot)\|_{p+\gamma}\le C\bigl(\|F\|_\gamma+\varphi(t)\bigr),\qquad\varphi(t)=\sup_{s\le t}\sup|w(s,\cdot)| .
\]
By \eqref{e:parabolic} \(\varphi(t)\) is at most the integral of \(\|F\|_\gamma+C\sup_{s'\le s}\|w(s',\cdot)\|_{p+\gamma}\) over \(s\in[0,t]\). So \(\varphi(t)\le C'\int_0^t(\|F\|_\gamma+\varphi(s))\,ds\), and by Gronwall's inequality \(\varphi(T)\le C''\|F\|_\gamma\). (In the proof of \cite[Theorem~2.4]{Boc13} the coefficients are frozen in balls of radius \(2R\). There \(R\) has to be small, and the term with the factor \(R^{-1}\) in (6.4) is estimated by \eqref{e:interpolation}.)
\end{proof}

Let \(Y\) be a measurable map of \([0,1]\) to \(\RR^n\). The functions \(a_\alpha(t,x-Y(t))\) and \(F(t,x-Y(t))\) are measurable, because \(a_\alpha(t,x)\) and \(F(t,x)\) are continuous in \(x\). They satisfy the same hypotheses as \(a_\alpha\) and \(F\) with the same numbers \(K\), \(\delta\) and \(\|F\|_\gamma\). So by Theorem~\ref{thm:boccia} there is exactly one \(v_Y\in\KK\) with
\begin{equation}\label{e:translated}
v_Y(t,x)=\int_0^t\Bigl(A\bigl(s,x-Y(s),D\bigr)v_Y(s,x)+F\bigl(s,x-Y(s)\bigr)\Bigr)\,ds ,
\end{equation}
and \(\|v_Y(t,\cdot)\|_{p+\gamma}\le C_1\|F\|_\gamma\) for all \(t\). By the uniqueness on \([0,t]\) the function \(v_Y(t,\cdot)\) depends only on the restriction of \(Y\) to \([0,t]\).

\begin{lemma}\label{lem:paths}
If \(Y_j\to Y\) almost everywhere in \([0,1]\) for \(j\to\infty\), then \(v_{Y_j}\to v_Y\) at every point.
\end{lemma}

\begin{proof}
The functions \(v_{Y_j}\) are bounded in \(\KK\), and by \eqref{e:translated} they are Lipschitz continuous in \(t\) with a constant that does not depend on \(j\) and \(x\). So every subsequence has a subsequence for which the derivatives of \(v_{Y_j}\) with respect to \(x\) of order at most \(p\) converge locally uniformly to those of a function \(v\in\KK\). Since \(a_\alpha(s,x-Y_j(s))\to a_\alpha(s,x-Y(s))\) and \(F(s,x-Y_j(s))\to F(s,x-Y(s))\) for almost every \(s\), the function \(v\) satisfies \eqref{e:translated}. Hence \(v=v_Y\).
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:parabolic}}{1.2}}\label{sec:proof}

First let \(m_0=0\). Let \(X_t\), \(t\ge0\), be the L\'evy process with the generator \(M\). So \(X_0=0\), the paths are continuous from the right and have limits from the left, \(X_{t+h}-X_t\) is independent of the \(X_s\) with \(s\le t\) and has the same distribution as \(X_h\), and for \(\xi\in\RR^n\)
\[
\EE\,e^{i\langle\xi,X_t\rangle}=e^{tM(\xi)},\qquad M(\xi)=-\sum_{j,k}m_{jk}\xi_j\xi_k+i\langle b,\xi\rangle+\int\bigl(e^{i\langle y,\xi\rangle}-1-1_{\{|y|\le1\}}i\langle y,\xi\rangle\bigr)\,d\nu(y) .
\]
We have \(Me^{i\langle\cdot,\xi\rangle}=M(\xi)e^{i\langle\cdot,\xi\rangle}\). So the formula
\begin{equation}\label{e:dynkin}
\EE\,\varphi(x+X_h)=\varphi(x)+\int_0^h\EE\,(M\varphi)(x+X_s)\,ds
\end{equation}
is true for \(\varphi=e^{i\langle\cdot,\xi\rangle}\). Since \(|M(\xi)|\le C(1+|\xi|^2)\), it is true for all rapidly decreasing \(\varphi\), and by approximation for all \(\varphi\in C^2(\RR^n)\) with bounded derivatives of order at most \(2\).

The letter \(C\) now stands for numbers that may depend on \(M\) and \(F\), but not on \(t\), \(h\), \(x\), \(\varphi\) and the path. By Taylor's formula \(\|M\varphi\|_\gamma\le C\|\varphi\|_{2+\gamma}\). Let \(\kappa(h)\) be the supremum of \(\EE\min(1,|X_s|^\gamma)\) over all \(s\in[0,h]\). Then \(\kappa(h)\to0\) for \(h\to0\), and by \eqref{e:dynkin}
\begin{equation}\label{e:shorttime}
\bigl|\EE\,\varphi(x+X_h)-\varphi(x)-h\,(M\varphi)(x)\bigr|\le C\,h\,\kappa(h)\,\|\varphi\|_{2+\gamma} .
\end{equation}

\emph{Step 1: the mean value.} For every path let \(v=v_X\) be the function in \eqref{e:translated} for \(Y=X\). Then \(\|v(t,\cdot)\|_{p+\gamma}\le C_1\|F\|_\gamma\), where \(C_1\) is the same for all paths and all \(M\), and \(v(t,\cdot)\) depends only on the \(X_s\) with \(s\le t\). For all \(t\) and \(x\) the value \(v(t,x)\) is a measurable function of the path. For let \(Y_j(s)=X_{i/j}\) for \(i/j\le s<(i+1)/j\). Then \(Y_j(s)\to X_s\) for almost every \(s\), because a path has at most countably many jumps. The value \(v_{Y_j}(t,x)\) depends only on the vectors \(X_{i/j}\) with \(i/j\le t\), and by Lemma~\ref{lem:paths} it is a continuous function of these vectors. By the same lemma it converges to \(v(t,x)\). Since \(v\) is continuous on \([0,1]\times\RR^n\), the values \(v(t,x+X_t)\) are measurable too.

So we can form the mean value
\begin{equation}\label{e:meanvalue}
w(t,x)=\EE\,v(t,x+X_t) .
\end{equation}
Since the norm of \(C^{p+\gamma}\) does not change under translations, \(\|w(t,\cdot)\|_{p+\gamma}\le C_1\|F\|_\gamma\) for \(0\le t\le1\).

\emph{Step 2: the equation for \(w\).} Let \(0\le t<t+h\le1\). First we consider the difference \(v(t,x+X_{t+h})-v(t,x+X_t)\). Since \(X_{t+h}-X_t\) is independent of the \(X_s\) with \(s\le t\), we can take the mean value for fixed \(X_s\), \(s\le t\), with \eqref{e:shorttime} for the function \(\varphi=v(t,\cdot+X_t)\). As \(M\) commutes with translations and mean values, the mean value of the difference is \(h\,(Mw)(t,x)+O(h\kappa(h))\). Now let
\[
g(s,z)=A(s,z-X_s,D)v(s,z)+F(s,z-X_s) .
\]
The norms \(\|g(s,\cdot)\|_\gamma\) are bounded, and by \eqref{e:translated}
\[
v(t+h,x+X_{t+h})-v(t,x+X_{t+h})=\int_t^{t+h}g(s,x+X_{t+h})\,ds .
\]
If we replace \(X_{t+h}\) by \(X_s\) on the right side, then its mean value changes at most by \(Ch\kappa(h)\), because \(X_{t+h}-X_s\) has the same distribution as \(X_{t+h-s}\). And \(g(s,x+X_s)\) is the sum of \(F(s,x)\) and of the value at \(x\) of \(A(s,x,D)\) applied to the function \(v(s,\cdot+X_s)\). So its mean value is \((A(s,x,D)w+F)(s,x)\). Together we have
\[
w(t+h,x)-w(t,x)=h\,(Mw)(t,x)+\int_t^{t+h}\bigl(A(s,x,D)w+F\bigr)(s,x)\,ds+O(h\kappa(h)) .
\]
In particular, \(w\) is Lipschitz continuous in \(t\), so that \(w\in\KK\), and \(Mw\) is continuous. We divide \([0,t]\) into \(j\) equal parts, add these formulas and let \(j\to\infty\). This gives \eqref{e:parabolic}.

\emph{Step 3: the uniqueness.} Let \(d\in\KK\) be the difference of two solutions of \eqref{e:parabolic}. We write \(M=\sum m_{jk}\partial_j\partial_k+M_1\). The part of the integral in \eqref{e:generator} over \(|y|\le r\) defines an operator from \(C^{2+\gamma}\) to \(C^\gamma\) whose norm tends to \(0\) for \(r\to0\), and the rest of \(M_1\) is continuous from \(C^{1+\gamma}\) to \(C^\gamma\). So by \eqref{e:interpolation} for every \(\eps>0\) there is a number \(C_\eps\) with
\[
\|M_1\varphi\|_\gamma\le\eps\,\|\varphi\|_{p+\gamma}+C_\eps\sup|\varphi|\qquad(\varphi\in C^{p+\gamma}) .
\]
The operator \(A(t,x,D)+\sum m_{jk}\partial_j\partial_k\) satisfies \eqref{e:conditions} with the same \(\delta\) and another number \(K\), because \(-\sum m_{jk}\xi_j\xi_k\le0\). We apply Theorem~\ref{thm:boccia} to this operator, the interval \([0,t]\) and the function \(M_1d\) in place of \(F\). For a small \(\eps\) this gives
\[
\sup_{s\le t}\|d(s,\cdot)\|_{p+\gamma}\le C\varphi(t),\qquad\varphi(t)=\sup_{s\le t}\sup|d(s,\cdot)| .
\]
By the equation for \(d\) we have \(\varphi(t)\le C\int_0^t\varphi(s)\,ds\) with another \(C\). Hence \(\varphi=0\).

\emph{Step 4: the case \(m_0>0\).} A function \(w\) satisfies \eqref{e:parabolic} if and only if \(e^{m_0t}w\) satisfies this equation with \(M+m_0\) in place of \(M\) and \(e^{m_0t}F\) in place of \(F\). So there is exactly one solution. By Step~3 for the interval \([0,t]\) the function \(w(t,\cdot)\) does not change if we replace \(F(s,\cdot)\) by \(0\) for \(s>t\), and we get \(e^{m_0t}\|w(t,\cdot)\|_{p+\gamma}\le C_1e^{m_0t}\|F\|_\gamma\). \qed

\medskip

If the coefficients of \(A\) do not depend on \(x\), then we do not need a process for the estimate at a fixed time \(t\). For example, let \(M=\sum m_{jk}\partial_j\partial_k\), and let \(Z\) be one Gaussian vector with the mean value \(0\) and the covariance matrix \(2(m_{jk})\). For every value of \(Z\) let \(v(s,x)\), \(0\le s\le t\), be the solution of \(\partial_sv=A(s,D)v+F(s,x+\sqrt{t-s}\,Z)\) with \(v(0,\cdot)=0\). Then \(w(t,x)=\EE\,v(t,x)\), because \(\sqrt{t-s}\,Z\) has the same distribution as \(X_{t-s}\), and \(A(s,D)\) commutes with translations. So the estimate for \(w(t,\cdot)\) follows from the one for \(v(t,\cdot)\) and an integral over \(\RR^n\) with a Gaussian density. If \((m_{jk})\) depends on the time, then we take the vector \(\bigl(2\int_s^t(m_{jk}(r))\,dr\bigr)^{1/2}Z\) with a standard Gaussian vector \(Z\). Krylov and Priola \cite{KrPr17} write that it is a very challenging problem to find a purely analytic proof of their estimates. For the estimates in H\"older norms this is such a proof, with \(A(s,D)=\partial_1^2\). It does not give the estimates in \(L^q((0,T)\times\RR^n)\), because \(v\) depends on \(t\).

\section{Elliptic systems}\label{sec:elliptic}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
Let \(u\in C^{p+\gamma}\) and \(f=A(x,D)u+Mu\). The function \(w(t,x)=tu(x)\) satisfies \eqref{e:parabolic} with \(A(t,x,D)=A(x,D)\) and \(F(t,x)=u(x)-tf(x)\). So Theorem~\ref{thm:parabolic} for \(t=1\) gives \(\|u\|_{p+\gamma}\le C_1(\|f\|_\gamma+\|u\|_\gamma)\). By \eqref{e:interpolation} we have \(C_1\|u\|_\gamma\le\frac12\|u\|_{p+\gamma}+C_2\sup|u|\), where \(C_2\) does not depend on \(M\).
\end{proof}

A similar function gives an estimate without the term \(\sup|u|\), and with it the solvability.

\begin{proposition}\label{prop:solvability}
There are numbers \(\lambda_0\) and \(C\) that depend only on \(n\), \(N\), \(p\), \(\gamma\), \(K\) and \(\delta\) with the following property. For all \(A(x,D)\) with \eqref{e:conditions}, all \(M\) as in \eqref{e:generator}, all \(\lambda\ge\lambda_0\) and all \(f\in C^\gamma\) the equation \(A(x,D)u+Mu-\lambda u=f\) has exactly one solution \(u\in C^{p+\gamma}\), and \(\|u\|_{p+\gamma}\le C\|f\|_\gamma\).
\end{proposition}

\begin{proof}
Let \(u\in C^{p+\gamma}\) and \(f=A(x,D)u+Mu-\lambda u\). The function \(w(t,x)=(e^{\lambda t}-1)u(x)\) satisfies \eqref{e:parabolic} with \(F(t,x)=\lambda u(x)-(e^{\lambda t}-1)f(x)\). So Theorem~\ref{thm:parabolic} for \(t=1\) gives
\[
(e^\lambda-1)\|u\|_{p+\gamma}\le C_1\bigl(\lambda\|u\|_\gamma+(e^\lambda-1)\|f\|_\gamma\bigr) .
\]
Since \(\|u\|_\gamma\le C\|u\|_{p+\gamma}\), it follows that \(\|u\|_{p+\gamma}\le2C_1\|f\|_\gamma\) for all \(\lambda\ge\lambda_0\), if \(\lambda_0\) is large. For the existence we consider the operators \(L_\tau=-(1-\tau)(-\Delta)^{p/2}+\tau A(x,D)+\tau M-\lambda\) from \(C^{p+\gamma}\) to \(C^\gamma\) for \(0\le\tau\le1\). They depend continuously on \(\tau\), and the estimate is true for all of them with the same numbers \(C_1\) and \(\lambda_0\), if we choose these numbers for \(\min(\delta,1)\) in place of \(\delta\) and for a larger number \(K\). The operator \(L_0\) is invertible; its inverse is the convolution with the function whose Fourier transform is \(-(|\xi|^p+\lambda)^{-1}\). So \(L_1\) is invertible by the method of continuity.
\end{proof}

The proof works for other norms that do not change under translations. We give the result for Sobolev spaces. For systems whose coefficients are only measurable in \(t\) the estimates in \(L^q\) are due to Dong and Kim \cite{DoKi11}.

\begin{theorem}\label{thm:sobolev}
Let \(1<q<\infty\), and let \(\omega\) be a bounded function on \((0,\infty)\) with \(\omega(r)\to0\) for \(r\to0\). There is a number \(C\) that depends only on \(n\), \(N\), \(p\), \(q\), \(K\), \(\delta\) and \(\omega\) with
\[
\|u\|_{W^{p,q}}\le C\bigl(\|A(x,D)u+Mu\|_{L^q}+\|u\|_{L^q}\bigr)
\]
for all \(u\in W^{p,q}(\RR^n)^N\), all \(M\) as in \eqref{e:generator} and all operators \(A(x,D)\) with measurable coefficients \(|a_\alpha|\le K\) that satisfy the second inequality in \eqref{e:conditions} and \(|a_\alpha(x)-a_\alpha(x')|\le\omega(|x-x'|)\) for \(|\alpha|=p\).
\end{theorem}

\begin{proof}
The operator \(M\) is continuous from \(W^{2,q}\) to \(L^q\). If we replace the coefficients \(a_\alpha\) by their convolutions with a smooth probability density, then the hypotheses remain true with the same \(K\), \(\delta\) and \(\omega\), and in the limit we get \(A(x,D)u\) in \(L^q\). So we can suppose that \(u\in C_c^\infty(\RR^n)^N\) and that all derivatives of the coefficients are bounded. Let \(f=A(x,D)u+Mu\).

First let \(m_0=0\), and let \(F(t,x)=u(x)-tf(x)\). By Section~\ref{sec:proof} we have \(tu(x)=\EE\,v(t,x+X_t)\), where \(v=v_X\) is the solution of \eqref{e:translated} for \(Y=X\). For functions \(z\) on \((0,1)\times\RR^n\) let \(|||z|||\) be the sum of the norms of \(\partial_x^\alpha z\), \(|\alpha|\le p\), in \(L^q((0,1)\times\RR^n)\). By \cite[Theorem~2.3 and Remark~2.4]{DoKi11} the equation \eqref{e:translated} for \(Y=X\) also has a solution \(\tilde v\) with \(|||\tilde v|||\le C_2\|F\|_{L^q}\), and \(C_2\) depends only on the numbers in the theorem, because the mean oscillation of \(a_\alpha(\cdot-X_t)\) in a ball of radius \(r\) is at most the supremum of \(\omega\) on \((0,2r)\) for every \(t\). For \(0<\eta\le1\) let \(\psi(x)=e^{-\eta\sqrt{1+|x|^2}}\) and \(z=\psi(v-\tilde v)\). Then \(|||z|||<\infty\), because the derivatives of \(v\) are bounded, and \(z\) satisfies the same equation as \(\tilde v\) with a function in place of \(F\) whose norm in \(L^q\) is at most \(C\eta\,|||z|||\). So \(|||z|||\le C\eta\,|||z|||\), and for small \(\eta\) we get \(z=0\) and \(v=\tilde v\). By Minkowski's inequality, and because translations do not change the norm of \(L^q(\RR^n)\),
\[
|||tu|||\le\EE\,|||v|||\le C_2\bigl(\|u\|_{L^q}+\|f\|_{L^q}\bigr) .
\]
The left side is \((q+1)^{-1/q}\) times the norm of \(u\) in \(W^{p,q}\). If \(m_0>0\), then we use \(te^{m_0t}u(x)\), \(M+m_0\) and \(e^{m_0t}F\) in place of \(tu(x)\), \(M\) and \(F\). The integral of \(t^qe^{qm_0t}\) over \([0,1]\) is at least \((q+1)^{-1}\) times the integral of \(e^{qm_0t}\). So we get the same estimate.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:constant}}]
Let \((T_su)(x)=e^{-m_0s}\,\EE\,u(x+X_s)\), where \(X\) is the L\'evy process with the generator \(M+m_0\). Then \(\sup|T_su|\le\sup|u|\), \(T_s\) commutes with derivatives and convolutions, and by \eqref{e:dynkin} \(\partial_sT_su=T_sMu\) if \(u\in C^2(\RR^n)\) has bounded derivatives of order at most \(2\). For \(s>0\) let \(E_s\) be the function with the Fourier transform \(e^{sA(\xi)}\). By the condition on the eigenvalues \(|e^{sA(\xi)}|\le C(1+s|\xi|^p)^{N-1}e^{-\delta s|\xi|^p}\). So \(E_s\) is rapidly decreasing, and \(E_s(x)=s^{-n/p}E_1(s^{-1/p}x)\).

Let \(u\in C^{p+\gamma}\), \(f=A(D)u+Mu\) and \(|\alpha|=p\). The derivative of \(T_s(E_s*\partial^\alpha u)\) with respect to \(s\) is \(g_s=T_s(\partial^\alpha E_s*f)\). For \(s\to0\) the function \(T_s(E_s*\partial^\alpha u)\) converges to \(\partial^\alpha u\). For \(s\to\infty\) it converges to \(0\), because it is equal to \(T_s(\partial^\alpha E_s*u)\) and so at most \(Cs^{-1}\sup|u|\). Hence
\[
\partial^\alpha u(x)-\partial^\alpha u(x')=-\int_0^\infty\bigl(g_s(x)-g_s(x')\bigr)\,ds .
\]
The integral of \(\partial^\alpha E_s\) is \(0\). So \(|g_s|\le\int|\partial^\alpha E_s(y)|\,|y|^\gamma dy\,[f]_\gamma=Cs^{-1+\gamma/p}[f]_\gamma\), and in the same way \(|\nabla g_s|\le Cs^{-1-1/p+\gamma/p}[f]_\gamma\). We use the first estimate for \(s<|x-x'|^p\) and the second one for \(s>|x-x'|^p\), and see that the integral is at most \(C|x-x'|^\gamma[f]_\gamma\).
\end{proof}

\section{One equation on the line}\label{sec:line}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:line}}]
\emph{The number \(\Lambda_\gamma\).} Let \(r>0\), \(q=1-e^{-r}\), \(P=\int_0^\infty re^{-rs}s^\gamma\,ds=\Gamma(1+\gamma)r^{-\gamma}\) and \(Q=\int_0^1re^{-rs}s^\gamma\,ds\). Then \(\Phi_\gamma(r)=1-q+qP+Q\). This converges to \(1\) for \(r\to0\) and to \(0\) for \(r\to\infty\), and it is larger than \(1\) for small \(r\), because then \(P>1\). So the maximum exists, and \(\Lambda_\gamma>1\). The part of the integral \(P\) over \(s>1\) is \(e^{-r}\int_0^\infty re^{-rs}(1+s)^\gamma\,ds<(1-q)(1+P)\). Therefore \(P<Q+(1-q)(1+P)\), that is, \(qP<Q+1-q\). Since \(Q<q\), we get \(\Phi_\gamma(r)<2(1-q)+2Q<2\). For fixed \(r\) the limit of \(\Phi_\gamma(r)\) is \(2(1-e^{-r})/r\) for \(\gamma\to1\) and \(2-e^{-r}\) for \(\gamma\to0\). The first limit is close to \(2\) for small \(r\), and the second one for large \(r\). So \(\Lambda_\gamma\to2\) in both cases.

\emph{The inequality.} For \(r>0\) let \(H_r(x)=re^{-rx}\) for \(x>0\) and \(H_r(x)=0\) for \(x\le0\). First we show
\begin{equation}\label{e:onesided}
[f-H_r*f]_\gamma\le\Lambda_\gamma[f]_\gamma
\end{equation}
for all bounded functions \(f\in C^\gamma(\RR)\). Let \(v=f-H_r*f\), \(x\in\RR\) and \(d>0\). Then
\[
v(x)-v(x+d)=f(x)-f(x+d)-\int_0^\infty re^{-rs}f(x-s)\,ds+\int_0^\infty re^{-rs}f(x+d-s)\,ds .
\]
The part of the last integral over \(s>d\) is \(e^{-rd}\int_0^\infty re^{-rs}f(x-s)\,ds\). So the right side is the sum of the three terms
\begin{equation}\label{e:threeterms}
\begin{gathered}
e^{-rd}\bigl(f(x)-f(x+d)\bigr),\qquad(1-e^{-rd})\int_0^\infty re^{-rs}\bigl(f(x)-f(x-s)\bigr)\,ds ,\\
\int_0^dre^{-rs}\bigl(f(x+d-s)-f(x+d)\bigr)\,ds .
\end{gathered}
\end{equation}
With the substitution \(s=d\sigma\) we see that the sum of their absolute values is at most \(\Phi_\gamma(rd)\,d^\gamma[f]_\gamma\). This proves \eqref{e:onesided}.

Now let \(f=au''+bu'+cu\). If \(b=c=0\), then \(au''=f\). If \(c=0\) and \(b>0\), then \(g=bu'\) is the bounded solution of \(\frac abg'+g=f\), that is, \(g=H_{b/a}*f\). So \(au''=f-H_{b/a}*f\), and the inequality is \eqref{e:onesided}. If \(c=0\) and \(b<0\), then we replace \(x\) by \(-x\). Finally, let \(\lambda=-c>0\). Let \(r_1\) and \(r_2\) be the positive numbers with \(ar_1^2-br_1-\lambda=0\) and \(ar_2^2+br_2-\lambda=0\), and let
\[
G(x)=\kappa e^{-r_1x}\ (x\ge0),\qquad G(x)=\kappa e^{r_2x}\ (x\le0),\qquad\kappa=\frac1{a(r_1+r_2)} .
\]
Then \(aG''+bG'-\lambda G\) is \(-1\) times the point mass at \(0\). So \(u=-G*f\), because a bounded solution of \(au''+bu'-\lambda u=0\) is \(0\). Therefore
\[
au''=f-bu'+\lambda u=f-H*f,\qquad H=\lambda G-bG' .
\]
We have \(H(x)=\kappa(\lambda+br_1)e^{-r_1x}=\kappa ar_1^2e^{-r_1x}\) for \(x>0\) and \(H(x)=\kappa(\lambda-br_2)e^{r_2x}=\kappa ar_2^2e^{r_2x}\) for \(x<0\). So
\[
H(x)=p_1H_{r_1}(x)+p_2H_{r_2}(-x),\qquad p_j=\frac{r_j}{r_1+r_2},\qquad p_1+p_2=1 ,
\]
and \(f-H*f\) is the sum of the corresponding functions for \(H_{r_1}(x)\) and \(H_{r_2}(-x)\) with the factors \(p_1\) and \(p_2\). By \eqref{e:onesided} and its reflection we get \([au'']_\gamma\le(p_1+p_2)\Lambda_\gamma[f]_\gamma\).

\emph{No smaller number is sufficient for \(c=0\) and \(b\ne0\).} We can multiply the equation by a number and replace \(x\) by a multiple of \(x\). So we can suppose that \(a=1\) and that \(b=r\) is a point where \(\Phi_\gamma\) attains its maximum. Let \(f(x)=-|x|^\gamma\) for \(x\le0\), \(f(x)=(1-x)^\gamma-1\) for \(0\le x\le1\) and \(f(x)=-1\) for \(x\ge1\). Since \((s+t)^\gamma\le s^\gamma+t^\gamma\) for \(s,t\ge0\), we have \([f]_\gamma=1\). For \(j\ge1\) let \(f_j\) be the maximum of \(f\) and of the function \(-h_j^\gamma\), where \(h_j(x)\) is the distance from \(x\) to the complement of \((-4j,4j)\). Then \([f_j]_\gamma\le1\), \(f_j=f\) on \([-j,1]\), and \(f_j=0\) outside of \((-4j,4j)\). Let \(g_j=\frac1rH_r*f_j\), so that \(g_j'+rg_j=f_j\), and let \(u_j(x)=\int_{-\infty}^xg_j(s)\,ds\). Since \(g_j\) is integrable, we have \(u_j\in C^{2+\gamma}(\RR)\) and \(u_j''+ru_j'=f_j\). Moreover \(u_j''=f_j-H_r*f_j\), and so \(u_j''(0)-u_j''(1)\) is the sum of the three terms in \eqref{e:threeterms} for \(x=0\), \(d=1\) and \(f_j\) in place of \(f\). We have \(f(0)-f(1)=1\), \(f(0)-f(-s)=s^\gamma\) for \(s\ge0\) and \(f(1-s)-f(1)=s^\gamma\) for \(0\le s\le1\). So the sum converges to \(\Phi_\gamma(r)=\Lambda_\gamma\) for \(j\to\infty\).
\end{proof}

\section{A system that is parabolic only in the sense of Petrowsky}\label{sec:example}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:counterexample}}]
Let \(\varphi\ge0\) and \(\psi\ge0\) be smooth functions on \(\RR\) with period \(1\), \(\varphi\psi=0\) and \(\int_0^1\varphi\,ds=\int_0^1\psi\,ds=1\), and let
\[
B(s)=\begin{pmatrix}1&\varphi(s)\\\psi(s)&1\end{pmatrix} .
\]
The only eigenvalue of \(B(s)\) is \(1\), because \(\varphi\psi=0\). Let \(v_0=\bigl(\begin{smallmatrix}1\\-1\end{smallmatrix}\bigr)\). The integral of \(B(s)v_0\) over \([0,1]\) is \(0\). So there is a smooth function \(g\) with period \(1\) and \(g'=Bv_0\). For \(k,b>0\) let \(u(x)=e^{ikx_2}(v_0+k^2b^{-1}g(x_1))\). Then
\[
B(x_1)\Delta u+b\,\partial_1u=k^2b^{-1}e^{ikx_2}B(x_1)\bigl(g''(x_1)-k^2g(x_1)\bigr) .
\]
For a fixed \(k\) this converges to \(0\) in \(C^\gamma(\RR^2)\) for \(b\to\infty\), and \(u\) converges to \(e^{ikx_2}v_0\) in \(C^{2+\gamma}(\RR^2)\). So if the estimate were true with a number \(C\) that does not depend on \(b\), then we would have \(\|e^{ikx_2}v_0\|_{2+\gamma}\le C|v_0|\) for all \(k>0\). This is false for large \(k\). If we take a function \(g\) with period \(1\) and \(g''=Bv_0\), then the same formula is true for \(b\,\partial_1^2\) in place of \(b\,\partial_1\). So the estimate is not true for \(M=b\,\partial_1^2\) either.
\end{proof}

The mean value of \(B\) over a period is \(\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)\), and this matrix has the eigenvalue \(0\). For large \(b\) the solutions see only this mean value. Under the condition of Legendre and Hadamard this cannot happen, because it is preserved by mean values.


\begin{thebibliography}{99}
\bibitem{Boc13} S.~Boccia, \emph{Schauder estimates for solutions of higher-order parabolic systems}, Methods Appl. Anal. 20 (2013), 47--68.
\bibitem{DoKi11} H.~Dong and D.~Kim, \emph{On the \(L_p\)-solvability of higher order parabolic and elliptic systems with BMO coefficients}, Arch. Ration. Mech. Anal. 199 (2011), 889--941.
\bibitem{DoZh15} H.~Dong and H.~Zhang, \emph{Schauder estimates for higher-order parabolic systems with time irregular coefficients}, Calc. Var. Partial Differential Equations 54 (2015), 47--74.
\bibitem{KrPr10} N.~V. Krylov and E.~Priola, \emph{Elliptic and parabolic second-order PDEs with growing coefficients}, Comm. Partial Differential Equations 35 (2010), 1--22.
\bibitem{KrPr17} N.~V. Krylov and E.~Priola, \emph{Poisson stochastic process and basic Schauder and Sobolev estimates in the theory of parabolic equations}, Arch. Ration. Mech. Anal. 225 (2017), 1089--1126.
\bibitem{MaMePr21} L.~Marino, S.~Menozzi and E.~Priola, \emph{Poisson process and sharp constants in \(L^p\) and Schauder estimates for a class of degenerate Kolmogorov operators}, Studia Math. 267 (2022), 321--346.
\bibitem{Sat99} K.~Sato, \emph{L\'evy Processes and Infinitely Divisible Distributions}, Cambridge Studies in Advanced Mathematics 68, Cambridge University Press, Cambridge, 1999.
\end{thebibliography}
\end{document}